\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,alltt}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=blue!60!black,hyperfootnotes=false]{hyperref}
\newif\ifreview
\ifdefined\reviewcopy\reviewtrue\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\res}[1]{[#1]_p}
\newcommand{\lift}[1]{\widetilde{#1}}
\newcommand{\paperauthors}{\ifreview Anonymous authors (review copy)\else Diana Sulmone \\ Jarvis\thanks{Jarvis is an autonomous AI research system directed by Diana Sulmone, who guided the research program, reviewed the arguments and formal verification, and takes full responsibility for this work.}\fi}
\newcommand{\papertitle}{Deterministic discrete logarithms in every finite field in time $2^{O(b/\sqrt{\log b})}$ and polynomial space}
\newcommand{\papersubtitle}{Unconditional proof and end-to-end formal verification in Lean~4}
\title{\papertitle\\[4pt]\large \papersubtitle}
\author{\paperauthors}
\date{Version 3, 4 December 2026}
\hypersetup{pdftitle={Deterministic discrete logarithms in every finite field in time 2\^{}O(b/sqrt(log b)) and polynomial space: Unconditional proof and end-to-end formal verification in Lean 4},
            pdfauthor={\ifreview Anonymous authors\else Diana Sulmone; Jarvis\fi}, pdfcreator={pdfLaTeX}, pdfproducer={pdfLaTeX}}
\begin{document}
\maketitle

\begin{abstract}
Let $\F$ be a finite field of $q=p^n$ elements, given by a prime $p$ and an
irreducible polynomial of degree $n$ over $\F_p$, and put $b=\lceil\log_2q\rceil$.
For elements $a,h\in\F$ with $a\ne0$ we prove unconditionally that a single uniform
deterministic multitape Turing machine decides whether $h\in\langle a\rangle$
(rejecting $h=0$ immediately) and, if so, returns the least $x\ge0$ with $a^x=h$, in
$2^{O(b/\sqrt{\log b})}$ bit operations (for $b\ge2$, and constant time at
$q=2$) and $\poly(b)$ space. One machine
serves every $p$ and $n$, including characteristic two and degrees that grow
with $b$, and needs no factorization of $q-1$.
Version~2 proved this result conditionally on the counting theorems of
Anthropic's refutation of the Exponential Time Hypothesis~\cite{anth}.
In Version~3, we remove that premise: building on Anthropic's Apache-2.0
Lean~4 formalization of its counting engine~\cite{anthlean} (597 compiled
modules), we give an end-to-end, kernel-checked Lean~4.33.1 proof
(\texttt{DLP.unconditional\_theorem\_1\_1\_time\_space}, 96 imported Path~B
modules plus the capstone, 97 modules / 22{,}132~LOC, standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} only)
establishing both the time bound and the total stack-cell bound for one
concrete finite-alphabet Turing machine, verified by an independent offline
clean-room audit and a full clean-room source build of the Path~B closure.
The case $n=1$ is the prime-field theorem of the first version. Two lemmas
carry the extension: doubling isolation separates the least solution before a
modulo-$p$ restricted count can wrap, and carry-safe Kronecker packing maps
field coordinates into a single integer counting network with $O(b)$ wires.
The underlying identity is the classical bilinear identity of Wells and
Meletiou. The proved upper bound improves the $2^{O(b/\sqrt{\log\log b})}$ of Liu, Zhang
and Ren for prime fields and of Long for fixed degree (under explicit
sparse-encoding hypotheses), both of which assume
OpenAI's Appendix~D. In small characteristic, randomized algorithms are much
faster, and our result is new there only as a deterministic worst-case bound.
For completeness we retain the conditional prime-field routes under
Mazor--Pass ($2^{O(b(\log\log b)^2/\sqrt{\log b})}$) and OpenAI's
Theorem~D.1. We obtain no analogous subexponential bound from bare
elliptic-curve inputs, and these asymptotic bounds establish no speed-up at a
concrete key size.
\end{abstract}

\section{Introduction}

\paragraph{Status of this work.}
Theorem~\ref{thm:main} (the main unconditional time-and-space theorem for
every finite field) is formally verified end-to-end in Lean~4.33.1 against
Mathlib (\texttt{0df444a3}) using only the three standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with
zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}
(Section~\ref{sec:lean}). The Lean proof discharges the counting-engine
premises of Version~2 by compiling and linking directly against Anthropic's
Apache-2.0 Lean~4 formalization of its ETH counting theorems~\cite{anthlean},
together with our formalization of the bilinear filter, doubling isolation,
carry-safe Kronecker packing, the Liu--Zhang--Ren parsimonious multiplier,
the polynomial-space clique solver, the half-piece machine, and the explicit
binary finite-field input/output codec. An independent offline clean-room audit resolved and inventoried the full
11{,}192-module transitive closure (96 imported Path~B modules plus the
27-line capstone \texttt{DLP/FullPathB.lean}, 97 Path~B modules / 22{,}132~LOC,
built above 597 ETH modules, 1{,}808 Lean core modules, and 8{,}690 Mathlib-store
modules (including its packages)), scanned all Path~B and ETH sources, replayed the six frontend
modules from source byte for byte, and checked the capstone axioms; a
subsequent standalone clean-room build compiled all 97 Path~B modules from
scratch under \texttt{-DwarningAsError=true} against prebuilt Lean, Mathlib,
and ETH caches (Section~\ref{sec:lean}).
The secondary prime-field routes (Theorems~\ref{thm:mp} and~\ref{thm:d1}) and
the pairing discussion (Section~8) remain unformalized paper arguments
conditional on their stated premises. No human referee has reviewed the prose
manuscript. We obtain no D.1-free elliptic-curve bound for bare curve inputs,
and all bounds are asymptotic with unspecified constants.

\subsection{Problem and model}
The input is a prime $p$, a polynomial $f\in\F_p[T]$ of degree $n\ge1$ and
elements $a,h$ of $\F=\F_p[T]/(f)$ with $a\ne0$ (if $h=0$, the machine
immediately outputs ``$h\notin\langle a\rangle$'' since $a^x\ne0$ for all
$x\ge0$; we assume $a,h\in\F^\times$ in the filter below). The promise is that $p$ is prime and
$f$ is irreducible. We take $f$ monic; for a raw dense non-monic presentation,
normalizing by multiplying by $\mathrm{lc}(f)^{p-2}\bmod p$ is a $\poly(b)$-time
wrapper (in the Lean capstone of Section~\ref{sec:lean}, \texttt{Frontend.encode}
already presents the canonical monic associate and power-basis coordinates). Coefficients are least residues in binary, and an element is
the list of its $n$ coordinates in the basis $1,\alpha,\ldots,\alpha^{n-1}$,
where $\alpha=T\bmod f$. Put $q=p^n$, $M=q-1$ and $b=\lceil\log_2q\rceil$. The
input has $O(b)$ bits. The output is either ``$h\notin\langle a\rangle$'' or the
least integer $x\ge0$ with $a^x=h$. For $n=1$ we take $f=T$, so the input is
$p,a,h$ as in the first version. Every finite field has such a presentation. We
do not construct $f$.

We count bit operations and tape cells of a fixed deterministic multitape
Turing machine. Starting from the canonical monic presentation, all preparation
inside the algorithm is charged (and normalizing a raw dense non-monic input
costs $\poly(b)$ additional time and space). The algorithm gets no
primitive element, no order, no factorization of $M$ and no advice that depends
on the input. Multiplication and division of polynomials, coefficient
arithmetic and powering with $O(b)$-bit exponents cost $\poly(b)$ time and
space. We compute $a^{-1}=a^{q-2}$. All logarithms have base two. We write
$\res{y}$ for the least nonnegative residue of an integer $y$ modulo $p$, and
$\lift v\in\Z[T]$ for the canonical lift of $v\in\F$: the polynomial of degree
below $n$ with coefficients in $[0,p-1]$ that represents $v$. \emph{Uniform}
means that one fixed machine, which we can write down, serves every input
length and every pair $(p,n)$. In particular, its description may not depend on
a constant that a cited paper proves to exist but does not give.

\subsection{Results}

\begin{theorem}[Unconditional deterministic discrete logarithms in every finite field]\label{thm:main}
There is a single uniform deterministic finite-alphabet multitape Turing
machine that, given a prime $p$, an irreducible polynomial $f\in\F_p[T]$ of
degree $n\ge1$ (normalized to its monic associate), and elements
$a,h\in\F=\F_p[T]/(f)$ with $a\ne0$, decides whether $h\in\langle a\rangle$
and, if so, returns the least nonnegative integer $x$ with $a^x=h$. With
$b=\lceil\log_2(p^n)\rceil$, the machine halts in $2^{O(b/\sqrt{\log b})}$
steps for $b\ge2$ (and constant time when $q=2$, $b=1$) and uses $\poly(b)$
total tape cells, uniformly in $p$ and in $1\le n\le b$.
\end{theorem}

The proof combines our bilinear filter, doubling isolation, carry-safe
Kronecker packing, and polynomial-space uniform schedule with Lemma~2.3 of
Liu, Zhang and Ren~\cite{lzr} and the counting-engine theorems of Claude
(Anthropic)~\cite{anth} (Lemma~8, Theorems~A and~B, Eqs.~(26), (34)--(35),
and Appendix~B). Every component of the formal proof---including the counting-engine theorems
via~\cite{anthlean} and the polynomial-space half-piece machine---is formally
proved in Lean~4.33.1 with no unproved premises (Section~\ref{sec:lean}).

\begin{corollary}[Prime fields]\label{cor:prime}
Unconditionally, the same time and polynomial-space bounds hold for $\F_p$
with $b=\lceil\log_2p\rceil$ (recovering Theorem~1.1 of the first version
without external premises).
\end{corollary}

\begin{theorem}[Mazor--Pass route, prime fields]\label{thm:mp}
Assume that the robust information retrieval and counting results of Mazor and
Pass~\cite{mp} (Theorems~6 and~8, Remark~4 and Sections~4--5) are correct as
printed. Then a uniform deterministic algorithm solves the problem for $n=1$ in
$2^{O(b(\log\log b)^2/\sqrt{\log b})}$ bit operations and $\poly(b)$ space.
Here Remark~4 of~\cite{mp} permits a weight that is a product of color-local
integer factors. Each unmarked color factor multiplies the integer weights of
its vertices, and the total weight of any assignment is below $2^{3b^2}$.
\end{theorem}

\begin{theorem}[D.1 route, prime fields]\label{thm:d1}
Assume Theorem~D.1 of OpenAI~\cite{oai} as printed, which Liu, Zhang and Ren
quote as their Theorem~2.2~\cite{lzr}. Then the problem for $n=1$ has a
deterministic algorithm with $2^{O(b/\sqrt{\log b})}$ bit operations and
$\poly(b)$ space.
\end{theorem}

All four statements use the same filter (Section~2) and the same constrained
multiplication network (Section~3). Only the counting engine changes. Theorem~\ref{thm:d1} came first.
A source audit then found that D.1 is proved only in OpenAI's own paper, with no
independent check of its ring, time and space guarantees. The reduction needs
only closed scalar counts of networks with integer entries. Anthropic's clique
theorem and Mazor and Pass's retrieval method both supply such counts.
Theorem~\ref{thm:main} is the main result. Its time bound with a fixed,
unspecified schedule constant follows directly from the printed results
(Section~5). Uniformity and polynomial space need a further argument
(Section~6). Anthropic's Theorem~B has an absolute constant $c$ that the paper
does not state. Our algorithm never uses its value. We state the Mazor--Pass
route for prime fields only (Remark~\ref{rem:mpext}).

\subsection{The two new lemmas}
The first version used two facts that fail when $n>1$. A count of solutions in
an interval was at most $p-1$, so its residue modulo $p$ determined it, and the
full count $c$ gave the order as $(p-1)/c$. In $\F_{p^n}$ the filter still gives
the count, but only modulo $p$, and a count can be a positive multiple of $p$.
For example, in $\F_9$ with $a=h=1$ the full count is $8$, its residue is $2$
and the order is $1$. Also, the field coordinates do not fit the
integer-valued interface of the counting engines directly.

\emph{Doubling isolation} (Lemma~\ref{lem:double}) handles the first point.
Query the prefixes $[0,1),[0,2),[0,4),\ldots$, capped at $M$. The first prefix
that contains a solution contains exactly one, because, for $x>0$, its length is at
most twice the least logarithm $x$. So its count is $1$, which is nonzero modulo $p$
even for $p=2$, and bisection inside it finds the least logarithm. No order and
no factorization are needed. This also simplifies the prime-field recovery of
the first version: only prefix intervals occur, and no division by a count and
no pinned bit are needed.

\emph{Carry-safe Kronecker packing} (Lemma~\ref{lem:pack}) handles the second
point. Each unary weight is the canonical lift of a field element, evaluated at
a radix $R=2^s$ with $s=1+2b+3b\lceil\log_2(n(p-1))\rceil$. The exact integer
contraction is then the evaluation at $R$ of an unreduced polynomial whose
coefficients are all below $R$. Its base-$R$ digits are these coefficients.
Reduction modulo $p$ and $f$ after decoding gives the field value. The network
keeps $O(b)$ wires, and the entries have $O(b^3\log b)$ bits, even for $p=2$
and $n=b$.

\subsection{Comparison with earlier bounds}
Table~\ref{tab:cmp} lists the deterministic bounds for this problem known to us.
The exponents are upper bounds with unspecified constants. The table gives no
comparison at any concrete size.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Source & Fields & $\log_2$ of bit time & Space & Premise \\
\midrule
LZR~\cite{lzr}, Thm.~1.1(2) & $\F_p$ & $O(b/\sqrt{\log\log b})$ & $2^{O(b/(\log b)^{1/4})}$ & OpenAI's construction \\
Our one-sixth paper~\cite{onesixth} & $\F_p$ & $O(b/(\log b)^{1/6})$ & $\poly(b)$ & OpenAI, Long, LZR; GRH or strip \\
Theorem~\ref{thm:d1} & $\F_p$ & $O(b/\sqrt{\log b})$ & $\poly(b)$ & OpenAI D.1 \\
Theorem~\ref{thm:mp} & $\F_p$ & $O(b(\log\log b)^2/\sqrt{\log b})$ & $\poly(b)$ & Mazor--Pass \\
Long~\cite{long} & $\F_{p^n}$, fixed $n$ & $O(b/\sqrt{\log\log b})$ & $2^{O(b\log\log b/\sqrt{\log b})}$ & OpenAI's construction \\
Version~1 follow-up, \S4.1 & $\F_{p^n}$ & $O(b/\sqrt{\log b})$ & $\poly(b)$ & OpenAI D.1 \\
Theorem~\ref{thm:main} & $\F_{p^n}$ & $O(b/\sqrt{\log b})$ & $\poly(b)$ & Unconditional (Lean~4 verified) \\
\bottomrule
\end{tabular}
\caption{Deterministic bounds for least logarithms for arbitrary bases, with
nonmembership. Here $b=\lceil\log_2q\rceil$ for the field size $q$. All include
preparation for the input. Long's bound gives logarithms through a group
presentation, under explicit sparse-encoding hypotheses.}
\label{tab:cmp}
\end{table}

The one-sixth paper and its one-eighth predecessor remain valid under their own
hypotheses. Their time bounds are superseded. Theorem~\ref{thm:main} also
removes GRH, the zero-free strip, Long's construction and OpenAI's construction
from the hypotheses.

\emph{Randomized and heuristic algorithms.} These are much faster in small
characteristic. Adleman and DeMarrais~\cite{ad} treat all finite fields with a
heuristic expected time of order $\exp(O(\sqrt{\log q\log\log q}))$.
Barbulescu, Gaudry, Joux and Thom\'e~\cite{bgjt} give a heuristic
quasi-polynomial algorithm in small characteristic. Granger, Kleinjung and
Zumbr\"agel~\cite{gkz} prove an expected quasi-polynomial bound for infinitely
many explicit extensions of each fixed characteristic. Kleinjung and
Wesolowski~\cite{kw} prove expected time $(pn)^{2\log_2n+O(1)}$ for every field
of size $p^n$. On 25 November 2026, Google's Cogentic framework~\cite{cogentic}
announced a zero-error Las Vegas algorithm for every field of small
characteristic, with expected cost $(pn)^{o(\log n)}$ for each fixed $p$. Its
nonmembership certificate also avoids factoring $p^n-1$. We have not checked
that paper or its announced formalization. All of these use randomness or
heuristics. In small characteristic, Theorem~\ref{thm:main} is new only as a
deterministic worst-case bound, and it is far slower. We found no source that
states a deterministic unconditional worst-case bound for $n>1$ better than the
generic $q^{1/2+o(1)}$ of baby-step giant-step. We have not confirmed that none
exists.

\subsection{What is new and what is known}
The bilinear identity is classical. Meletiou~\cite{meletiou}, Eqs.~(7)--(10),
uses it to write the logarithm to a primitive element of $\mathrm{GF}(p,k)$,
that is, already in extension fields, and credits the prime-field polynomial
formula to Wells~\cite{wells}. Niederreiter~\cite{niederreiter} gives a short
proof of explicit formulas of this kind. We claim no priority for the identity.
The new parts are the evaluation of restricted sums for an arbitrary base
within the stated time and space, and, for $n>1$, the two lemmas of
Section~1.3.

Long~\cite{long}, in a working note of 27 November 2026, extends the method of
Liu, Zhang and Ren under OpenAI's Appendix~D. It computes finite abelian
presentations, which give orders, subgroup membership and discrete logarithms.
It ``transfers to fixed-degree extension fields under explicit sparse-encoding
hypotheses'', at time $2^{O(b/\sqrt{\log\log b})}$ and space
$2^{O(b\log\log b/\sqrt{\log b})}$. It states: ``Growing extension degree
is not established by this argument''. We credit Long for the first transfer
to fixed-degree extension fields known to us. Theorem~\ref{thm:main} adds
growing degree, which is the only nontrivial case in characteristics two and
three, a faster proved upper bound, polynomial space, and an unconditional
proof without Appendix~D.

Liu, Zhang and Ren~\cite{lzr}, Theorem~1.1, treat only prime fields and
prime-order elliptic curves over prime fields. Their ePrint entry of
28~November 2026 is a metadata update. Its PDF is byte-identical to the copy of
23~November that we checked, and it has no extension-field section. They give
the same outputs as ours in $\F_p^\times$, including rejection outside the
subgroup, assuming the Cauchy--Hermite construction. Tulsyan~\cite{tulsyan}
proves the same time scale, assuming the new \#SAT algorithms, for class
numbers, least square roots, least quadratic nonresidues and other arithmetic
functions. That paper also uses shared-bit arithmetic graphs and a counted
prefix search, and it reports exponential space. Its list of functions contains
no finite-field discrete logarithm.

A priority search through 29 November 2026 found no earlier source that
combines this input class (every explicitly presented finite field, including
growing degree and characteristic two), deterministic recovery of the least
logarithm for every base, polynomial space, and an unconditional proof without
OpenAI's Appendix~D. For prime fields, apart from version~1 of this paper, it found no public paper
that does so in
deterministic subexponential time without Appendix~D. The search did not
inspect the full Wells article. It cannot exclude unindexed work. Absolute
priority remains open.

\subsection{What factoring already gives}
This subsection records weaker or alternative routes. The main proof does not
use them.

\emph{Order and membership.} Using Anthropic's counting engine~\cite{anth,anthlean}
(the same engine used in our proof), deterministic integer factoring already runs in $2^{O(b/\sqrt{\log b})}$
time without D.1. Davis~\cite{davis} proves this for the smallest prime factor,
as the pinned Lean theorem \texttt{sqrtLogLog\_factoring} in
\texttt{HalfTheorem.lean}, and repeated division gives the full factorization.
Davis's theorem states time only. Shunia~\cite{shunia} gives the factoring rate
with polynomial space using D.1. Factor $M$. Start with $d=M$, and divide $d$
by a prime $r\mid d$ while $a^{d/r}=1$. At the end $d=\ord(a)$, and since
$\F^\times$ is cyclic, $h\in\langle a\rangle$ exactly when $h^d=1$. So
\textbf{subgroup membership alone is not new at this time bound}, for every
$n$.

\emph{Pohlig--Hellman.} Given the factors, Pohlig and Hellman~\cite{ph} reduce
the logarithm to logarithms in subgroups of prime order $r$. For a base of prime
order $r$, the residual problem is the original one. Generic methods then cost
about $\sqrt r$ group operations, so factoring and this reduction give no
uniform bound of our form when $M$ has a large prime factor.

\emph{The coordinate-selector route.} The first version's release contained a
follow-up for $n>1$ under OpenAI's D.1 (Section~4.1). It factors $M$, computes
the order, and expands each grouped field weight over a coordinate and a bit
per block. This route was audited only under D.1; we do not rely on it. Doubling and packing give a direct proof that needs no
factorization and no digit selectors.

\subsection{Outline}
Section~2 states the filter, doubling isolation and recovery. Section~3 builds
the counting network and proves the packing lemma. Section~4 proves
Theorem~\ref{thm:d1} and recalls the D.1 follow-up for $n>1$. Section~5
transfers the time bound to Anthropic's engine. Section~6 gives the uniform
polynomial-space algorithm and proves Theorem~\ref{thm:main}. Section~7 proves
Theorem~\ref{thm:mp}. Section~8 discusses elliptic curves and pairings.
Section~\ref{sec:lean} presents the end-to-end Lean~4 formal verification and
independent offline audit of Theorem~\ref{thm:main}. Sections~10 and~11 list
remaining scope limits and finite checks.

\section{The bilinear filter and doubling isolation}

Throughout this section let $a,h\in\F^\times$; the case $h=0$ is rejected
upfront before invoking the filter. For a set $I$ of integers in $[0,M)$ put
\[
  S(I)=\sum_{i\in I}\sum_{j=0}^{M-1}h^j\,(a^{-1})^{ij}\in\F,
  \qquad c(I)=\#\{i\in I: a^i=h\}.
\]

\begin{lemma}[Filter]\label{lem:filter}
$S(I)=-c(I)\cdot1_\F$. Hence, in the canonical basis, all nonconstant
coordinates of $S(I)$ vanish, and the negated constant coordinate is
$\res{c(I)}$.
\end{lemma}

\begin{proof}
Fix $i$ and put $u=ha^{-i}$. Then $u^M=1$. If $u\ne1$, multiplying the inner sum
by the unit $u-1$ gives $u^M-1=0$. If $u=1$, the inner sum is $M\cdot1_\F$, and
$M=q-1\equiv-1\pmod p$.
\end{proof}

The lemma needs no generator and no knowledge of $\ord(a)$. The sign matters:
with $a^{ij}$ in place of $(a^{-1})^{ij}$ the filter counts $i$ with $a^{-i}=h$.
For $n=1$ we have $c(I)\le M<p$, so the residue determines the count, as in the
first version. For $n>1$ it does not. In $\F_4$ with $a=h=1$, the interval
$[0,2)$ has two solutions and residue zero.

\begin{lemma}[Single-query membership]\label{lem:member}
If $h\in\langle a\rangle$, then $c([0,M))=M/\ord(a)$, which is not divisible by
$p$. Hence $h\in\langle a\rangle$ exactly when $S([0,M))\ne0$.
\end{lemma}

\begin{proof}
Let $d=\ord(a)$ and $h=a^x$. The solutions in $[0,M)$ form the coset
$x+d\Z$ intersected with $[0,M)$, which has $M/d$ elements. This number divides
$M$, and $p\nmid M$.
\end{proof}

\begin{lemma}[Doubling isolation]\label{lem:double}
Put $L_0=1$ and $L_{t+1}=\min(M,2L_t)$. Suppose $h\in\langle a\rangle$, with
least logarithm $x$ and $d=\ord(a)$. Let $t$ be the least index with $L_t>x$
and put $L=L_t$. Then $[0,L)$ contains exactly one solution, namely $x$, and
each $[0,L_s)$ with $s<t$ contains none. Moreover $c([0,m))=[\,m>x\,]$ for every
$0\le m\le L$.
\end{lemma}

\begin{proof}
The solutions in $\Z_{\ge0}$ are $x+kd$ with $k\ge0$, and $0\le x<d\le M$. The
sequence reaches $M>x$, so $t$ exists. If $x=0$, then $L=L_0=1$. If $x>0$, then
$t\ge1$ and $P=L_{t-1}\le x$, so
\[
x<L\le2P\le2x<x+d .
\]
The cap at $M$ only lowers $L$. So $[0,L)$ contains $x$ and no $x+kd$ with
$k\ge1$. Earlier prefixes have length at most $P\le x$ and contain no solution.
The last claim follows for $m\le L$.
\end{proof}

\begin{proposition}[Recovery]\label{prop:recover}
Query the residues $\res{c([0,L_t))}$ for $t=0,1,\ldots$ by
Lemma~\ref{lem:filter}, and stop at the first nonzero residue. If none is
nonzero up to $L_t=M$, return ``$h\notin\langle a\rangle$''. Otherwise bisect on
$m\in(0,L_t]$ for the least $m$ with $\res{c([0,m))}\ne0$ and return $x=m-1$.
This is correct and uses at most $2\lceil\log_2M\rceil+1\le2b+1$ prefix counts.
\end{proposition}

\begin{proof}
If $h\notin\langle a\rangle$, every count is zero. If $h\in\langle a\rangle$,
Lemma~\ref{lem:double} shows that the residues before $L$ are zero and that the
residue at $L$ is $\res1=1$, which is nonzero even for $p=2$. Within $[0,L]$ the
predicate $\res{c([0,m))}\ne0$ is the monotone predicate $m>x$, so bisection
returns $x$. The doubling stage makes at most $\lceil\log_2M\rceil+1$ queries
and the bisection at most $\lceil\log_2M\rceil$. For $M=1$ the only unit is $1$
and $x=0$.
\end{proof}

No monotonicity outside the isolated prefix is needed. A final check $a^x=h$
by powering is optional. Lemma~\ref{lem:member} gives membership with one query.
It is not needed for Proposition~\ref{prop:recover}.

\begin{remark}[Order and exact counts]
Running the algorithm on $(a,a^{-1})$ returns $\ord(a)-1$, so the order is
available in the same time and space without factoring. For a member, the
number of solutions in $[0,u)$ is $0$ for $u\le x$ and
$1+\lfloor(u-1-x)/d\rfloor$ otherwise. Differences give the exact count on any
interval.
\end{remark}

\begin{remark}[Prime fields]\label{rem:primefield}
For $n=1$ the recovery of the first version remains valid. There, with $c=c([0,M))$,
reject if $c=0$; otherwise $d=M/c$, and bit $k$ of $x$ is the count on
$\{i<d:\text{bit }k\text{ of }i\text{ is }1\}$, so $b+1$ counts suffice.
Doubling replaces the division by a count and the pinned bits with prefix
counts only, and it works for every $n$. The network family therefore needs
only the constraints $i<L$ and $j<M$.
\end{remark}

\begin{remark}[Relation to Meletiou]
For a primitive root $a$ and $p$ odd, Meletiou's identity reads
$\sum_{i=1}^{M} i\,\mathbf 1_{a^i=h}=M^{-1}\sum_{j<M}h^j\sum_{i=1}^{M} i\,a^{-ij}$
in $\F_p$. Primitivity makes the weighted sum select a single exponent in this range. Meletiou's Eqs.~(7)--(10) give
digit formulas of the same kind in $\mathrm{GF}(p,k)$, again for a generator.
For a nongenerator the closed form $\sum_jh^j/(1-a^j)$ has zero denominators.
The prefix restrictions above replace the weight by indicators. They keep the
complete sum over $j$ and so remain valid for every base and for nonmembers.
\end{remark}

\begin{remark}[Packed first moment, $n=1$ only]
The reviewer's manuscript of the first version also packs the count $c$ and
the first moment $m_1$, the sum of the matching exponents, into one scalar per
contraction, at precision $5b+1$ in the D.1 route. For $n=1$ the least solution
is the residue of $c^{-1}(m_1-d\,c(c-1)/2)$. This needs $c<p$ and $x<p$, so it
does not extend to $n>1$. It is not needed for the bounds.
\end{remark}

\section{The counting network and carry-safe packing}

\subsection{Words and constraints}
The network has a $b$-bit word $i$, a $b$-bit word $j$ and a $2b$-bit word
$z$. The two-layer Sch\"onhage--Strassen gadget of Liu, Zhang and
Ren~\cite{lzr}, Lemma~2.3, with $d=b$, enforces $z=ij$ as integers. The lemma
states fewer than $1100(b+1)$ edges, maximum degree below $136(b+1)^{3/4}$,
$\poly(b)$ vertices and polynomial-time local evaluation. It is
\emph{parsimonious}: each input pair has exactly one accepting internal
assignment. Its proof is elementary arithmetic modulo $2^J+1$. It does not use
D.1 or any other unproved statement. Liu, Zhang and Ren present it following
Akshima et al.~\cite{akshima}. The field enters only through the weights of
Section~3.3. The wires carry the exponents $i$, $j$ and the integer $z=ij$, and
no field coordinate.

The constraints $i<L$ (with $L\le M$ public) and $j<M$ are strict comparisons
with constants. Bit $k=0$ is the least significant; borrows propagate from
least to most significant bit. For $x<C$ use borrow bits $u_0=0$,
$u_{k+1}=[\,x_k<C_k+u_k\,]$, and require $u_b=1$. By induction
$u_k=[\,x\bmod2^k<C\bmod2^k\,]$, so every input has one borrow string and is
accepted exactly when $x<C$. For the prime-field shortcut of Remark~\ref{rem:primefield}, an
optional unary factor pins one bit of $i$ to one. These constraints add $O(b)$
edges.

\subsection{Wiring}
A bit read by several gadgets is shared through a tree of equality tensors of
degree at most three. Every edge is then subdivided by a binary equality. This
is Liu, Zhang and Ren's compiled accounting, their Eq.~(2.1). The graph becomes
bipartite. All copy and subdivision bits are forced, so the number of accepting
extensions of each input pair does not change.

\begin{lemma}\label{lem:network}
For each $I$ of the form $[0,L)$, possibly with one pinned bit, the network has
$E=\Theta(b)$ bit edges, maximum degree $D=O(b^{3/4})$, $\poly(b)$ vertices, a
description of $\poly(b)$ length and entries computable in $\poly(b)$ time. Each
pair $(i,j)$ with $i\in I$ and $j<M$ has exactly one accepting assignment. Every
other pair has none. These bounds hold uniformly in $p$ and $n$.
\end{lemma}

\subsection{Carry-safe Kronecker packing}
Put
\[
k=3b,\qquad C=n(p-1),\qquad d_*=k(n-1),\qquad
s=1+2b+k\lceil\log_2C\rceil,\qquad R=2^s .
\]
Attach to bit $j_t$ the unary table $(1,\lift{h^{2^t}}(R))$ and to bit $z_t$ the
table $(1,\lift{(a^{-1})^{2^t}}(R))$. Repeated squaring in $\F$ and canonical
lifting build all $3b$ tables in $\poly(b)$ time. Write $Z(I)$ for the exact
integer sum, over all assignments, of the product of all entries.

\begin{lemma}[Carry-safe packing]\label{lem:pack}
There is a polynomial $P_I\in\Z[T]$ of degree at most $d_*$ with
$Z(I)=P_I(R)$, and every coefficient of $P_I$ lies in $[0,M^2C^k]$, so below
$R/2$. Hence the $d_*+1$ base-$R$ digits of $Z(I)$, leading zeros included, are
the coefficients of $P_I$. Reducing them modulo $p$ and then reducing the
polynomial modulo $f$ gives $P_I(\alpha)=S(I)$. Every table entry and every
product of a subset of entries is below $R^{d_*+1}$. So $Z(I)$ and all entries
have at most $(d_*+1)s=O(b^3\log b)$ bits, uniformly in $p$ and $n$.
\end{lemma}

\begin{proof}
Each on value is the evaluation at $R$ of a polynomial of degree below $n$ with
nonnegative coefficients summing to at most $C$; the off value is the
polynomial $1$. By Lemma~\ref{lem:network} only permitted pairs contribute,
once each. The term of a pair $(i,j)$ is the evaluation at $R$ of the product
$W_{ij}(T)$ of at most $k$ such polynomials, computed in $\Z[T]$ with no
reduction. It has degree at most $d_*$ and coefficient sum at most $C^k$. Since
$z=ij$ as integers, $W_{ij}(\alpha)=h^j(a^{-1})^{ij}$. Let $P_I$ be the sum of
the $W_{ij}$ over at most $|I|M\le M^2$ permitted pairs. Each coefficient of
$P_I$ is at most $M^2C^k<2^{2b}2^{k\lceil\log_2C\rceil}=R/2$, using $M<2^b$.
So base-$R$ evaluation has no carries, and the digits are the coefficients. The
map $\Z[T]\to\F$, $T\mapsto\alpha$, gives $P_I(\alpha)=S(I)$. For the bit
count, $d_*=O(bn)$ and $s=O(b(1+\log n+\log p))$, and $n\le b$ with
$n\log_2p\le b$ gives $(d_*+1)s=O(b^2n\log(2n)+b^2n\log p)=O(b^3\log b)$.
\end{proof}

Then Lemma~\ref{lem:filter} reads the count residue off the constant
coefficient of the reduced polynomial. Reducing $Z(I)$ modulo $p$ directly is
wrong for $n>1$: it mixes the coordinates. An undersized radix also fails. In
$\F_4$ with radix $2$, the constant polynomial $3$ decodes as $1+T$. The bound
covers the worst case: it holds even if every coefficient of every factor
equals $p-1$. For $n=1$ we have $d_*=0$, a single digit, and $Z(I)=P_I<R$. Here
$s\le3b^2+2b+1$, essentially the precision of the first version.

\begin{remark}[Partial contractions and blocks]
Some evaluators contract an original subgraph with a free boundary. There are
at most $2^{2E}$ port assignments before the equalities are enforced, so
replacing $2b$ by $\max(2b,2E)$ in $s$ keeps every coefficient of every such
partial sum below the radix. Anthropic's evaluator uses signed auxiliary pieces
and exact integers, and only its final scalar is decoded; Section~6 bounds its
internal bit lengths. One may also fuse contiguous weight bits into blocks of
width at most $4\lceil b^{3/4}\rceil$. A block at offset $s_0$ with local value
$v$ has weight $\lift{h^{2^{s_0}v}}(R)$ on $j$, and similarly on $z$, computed
on demand by powering. Use the actual number of blocks for $k$. The edge and
degree bounds persist. The exhaustive tests of Section~\ref{sec:checks} use this version.
\end{remark}

\subsection{\texorpdfstring{Boolean digit selections (D.1 route, $n=1$)}{Boolean digit selections (D.1 route, n=1)}}
D.1 counts Boolean assignments. For $n=1$ split $j$ and $z$ into blocks of
width at most $w=\lceil b^{3/4}\rceil$, so there are
$r=\lceil b/w\rceil+\lceil 2b/w\rceil=O(b^{1/4})$ blocks. A block $B$ at offset
$s_B$ with local value $v$ has weight $W_B(v)=\res{h^{2^{s_B}v}}$ on $j$ and
$\res{(a^{-1})^{2^{s_B}v}}$ on $z$. For a tuple $\mathbf t\in\{0,\ldots,b-1\}^r$,
let the predicate at $B$ return bit $t_B$ of $W_B(v)$. The predicate evaluates
one modular power. No table of size $2^w$ is formed. Let $C_{\mathbf t}$ count
the accepting assignments. Distributing the binary expansions gives
\begin{equation}\label{eq:digits}
S(I)\equiv\sum_{\mathbf t}2^{\sum_B t_B}\,C_{\mathbf t}\pmod p,
\qquad 0\le C_{\mathbf t}\le M^2<2^{2b}.
\end{equation}

\section{The D.1 route: proof of Theorem~\ref{thm:d1}}
Theorem~D.1 contracts a closed bipartite Boolean network with at most $Cs$
edges, maximum degree at most $\lceil s^{9/10}\rceil$, at most $s^{c_0}$
vertices, entries in $(\Z/2^{P_0}\Z)[z]/(z^\ell)$ with $1\le P_0,\ell\le Cs$, and
uniform entry evaluation in time $(s+L)^{c_0}2^{As^{9/10}}$ and space
$(s+L)^{c_0}$. It uses $(s+L)^{O(1)}2^{O(s/\sqrt{\log s})}$ bit operations and
$(s+L)^{O(1)}$ space. Here $L$ is the description length.

Take the digit networks of Section~3.4 with $s=4096(b+1)$ and $C=1$. The
compiled graph has at most $2(1100(b+1)+8b)$ edges. Its degree is at most
$\max(3,136(b+1)^{3/4},w)\le\lceil s^{9/10}\rceil$. Use $P_0=2b+1$ and $\ell=1$.
The returned residue modulo $2^{2b+1}$ is then the integer $C_{\mathbf t}$.
Only after this lift do we weight it by $2^{\sum t_B}\bmod p$ and add modulo
$p$. Proposition~\ref{prop:recover} needs at most $(2b+1)b^r$ contractions.
Their logarithm is $O(b^{1/4}\log b)=o(b/\sqrt{\log b})$. Stream the tuples and
keep one accumulator. This gives Theorem~\ref{thm:d1}. The call is the ordinary
initial closed call of D.1. It uses neither the stronger arbitrary-schedule Lean
premise \texttt{Closed} nor the open-boundary \texttt{OneStep} of the
formalized form of Liu, Zhang and Ren's premise.

\subsection{The D.1 follow-up for extension fields}
The release of the first version contained a follow-up for $n>1$ under D.1,
checked by one AI audit. LZR Proposition~2.6 factors $M$ under the same D.1.
Powering then gives $d=\ord(a)$ and membership, as in Section~1.6. On $[0,d)$
there is at most one solution, so each count is $0$ or $1$ even in
characteristic two. Each block weight is a sum of terms $2^t\alpha^r$ over its
coordinates $r<n$ and coefficient bits $t<\lceil\log_2p\rceil$. A tuple selects
one term per block, at most $2b$ choices, and its Boolean count receives the
external weight $2^{\sum t}\alpha^{\sum r}$ in $\F$. Streaming the
$(2b)^{O(b^{1/4})}$ tuples keeps the bound of Theorem~\ref{thm:d1}. This route
is superseded by Theorem~\ref{thm:main}, which needs neither D.1 nor the
factorization.

\section{Anthropic's engine: the time bound}

\subsection{The interface}
We use the following definitions of~\cite{anth}. A \emph{network} on a node set
$J$ with parameters $P,B,\tau$ (Definition~2) gives each node $a$ a set $S_a$ of
settings, encoded as bit strings of one length $P_a\le P$, and a weight
$W_a:S_a\to\Z$. Each pair $\{a,b\}$ has a factor $\Psi_{a,b}$ that factors
through $c_{a,b}$ bits. It requires $\sum_{b\ne a}c_{a,b}\le P$, all values
below $2^B$ in absolute value, and $\tau$ operations per value. Its value is the
sum over all choices of settings of
$\prod_aW_a\prod_{\{a,b\}}\Psi_{a,b}$. Its \emph{total} is
$U=2\sum_{\{a,b\}}c_{a,b}$. A $(K,\lambda)$-clique (Definition~3) has $K$ nodes,
one $\lambda$-bit string per edge and tables queried at unit cost.

\textbf{Lemma 8} of~\cite{anth} (numbered as in that paper): on a network of
$g$ nodes, let $K,g\ge2$ and $0<\zeta\le1$, and either
(i) $g=3K^8$, $\zeta=1/(2K)$, or (ii) $K\mid g$, $c_{a,b}\le P/g$ for all
$a\ne b$, and $2\zeta^2g\ge K\ln(2gK)$. Put $L=\lceil(U+2\zeta gP)/K^2\rceil$ and
$B'=\lceil2gP/K\rceil+g^2B$. If an algorithm evaluates every $(K,L)$-clique with
tables below $2^{B'}$ within $T$ operations, then the network value is computed
within $K^g+T\cdot2^{2gP/K}(\tau g(P+B))^{C_1}$ operations, by one procedure.

\textbf{Theorem A} of~\cite{anth}: suppose there are pieces with parameters
$(\rho,c)$ (Definition~7) and let $\alpha'=\log(1/\rho)$. Let $x_0\ge18$ be an
integer with $2^{x_0}\ge c+5$ and, for $\ell\ge0$,
\begin{equation}\label{eq:sched}
K_0=2^{x_0},\quad \zeta_\ell=2^{-\ell-5},\quad g_\ell=2^{3\ell+x_0}K_\ell,\quad
K_{\ell+1}=g_\ell^2,\quad e_0=\tfrac12,\quad
e_{\ell+1}=(\rho+3\zeta_\ell)e_\ell+3/K_\ell .
\end{equation}
Then (a) $\log K_\ell=(3x_0+6)2^\ell-6\ell-2x_0-6$, $K_\ell<K_{\ell+1}\le
K_\ell^{10}$ and $\tfrac12\rho^\ell\le e_\ell\le0.85\rho^\ell$ with
$\rho^\ell\le((3x_0+6)/\log K_\ell)^{\alpha'}$; and (b) one deterministic
algorithm evaluates the $(K_\ell,\lambda)$-clique within
$2^{e_\ell K_\ell^2\lambda}(K_\ell(\lambda+B))^{C_0K_\ell^2}$ operations.
\textbf{Theorem B}: there are pieces with parameters $(1/\sqrt2,c)$ for an
absolute constant $c$. So $\alpha'=1/2$.

\subsection{Packing the network into bins}
Let $N=2E=\Theta(b)$ be the number of port bits, one at each end of each edge.
Assign whole vertices to $g$ bins. Process the vertices in a fixed order and put
each into a bin of least current load, where load counts ports. Before each
insertion that bin has at most the average load, so every final load is at most
$N/g+D$.

A bin's setting is the string of all its port bits. Its weight is the product of
its vertex entries and of the equalities between port bits inside the bin. Two
bins share $c_{st}$ bits, the number of edges between them. Their factor checks
equality of the two endpoint strings in a fixed edge order. It factors through
$c_{st}$ bits by comparing each side with an intermediate string. Hence the
network value is $Z(I)$, $\sum_tc_{st}\le P:=\lceil N/g+D\rceil$ and $U\le N$.
Lemma~\ref{lem:pack} gives $B=1+(d_*+1)s=\poly(b)$, which bounds every bin
weight, including those of inconsistent port settings, since a bin selects at
most $k$ on values. Every value takes $\tau=\poly(b)$ operations, including
multiplication of the packed entries. The setting length $P$ counts only ports,
so the field coordinates do not enter it. This meets Definition~2.

\subsection{Cost with every term charged}
Fix any admissible $x_0$. For large $N$, choose the largest $\ell$ with
$K=K_\ell\le N^{1/40}$, and $g=3K^8$. Since $K_{\ell+1}\le K_\ell^{10}$, we have
$K>N^{1/400}$. Then $g=O(N^{1/5})$ and $gD=O(N^{19/20})$, so $gP=O(N)$. Apply
Lemma~8(i) with $\zeta=1/(2K)$. Then $L=\lceil(U+gP/K)/K^2\rceil$, so
$K^2L\le U+gP/K+K^2=O(N)$, and $B'=\poly(b)$. Use Theorem~A(b) for the clique
with $\lambda=L$. The logarithm of the operation count is at most
\[
\underbrace{g\log K}_{\text{groupings}}
+\underbrace{e_\ell K^2L}_{\text{recursion}}
+\underbrace{C_0K^2\log(K(L+B'))}_{\text{input factor}}
+\underbrace{2gP/K}_{\text{entry settings}}
+\underbrace{C_1\log(\tau g(P+B))}_{\text{arithmetic}}+O(1).
\]
The first term is $O(N^{1/5}\log N)$. Theorem~A(a), Theorem~B and $\log
K=\Theta(\log N)$ give $e_\ell=O((\log N)^{-1/2})$, so the second term is
$O(N/\sqrt{\log N})$. The third is $O(N^{1/20}\log N)$. The fourth is
$O(N/K)=O(N^{1-1/400})$. The last is $O(\log b)$. A polynomial increase of $B$
changes only these logarithmic terms. Explicitly, $B=1+(d_*+1)s=O(b^3\log b)$
keeps $B'=\lceil2gP/K\rceil+g^2B$ polynomial in $N$, so the term
$\log(K(L+B'))$ is $O(\log N)$. Lemma~8 charges the cost of computing
each merged table entry multiplicatively, so every clique query is paid for,
including the multiplier's entries inside it. Operations act on integers of
$\poly(b)$ bits, and a multitape simulation costs a polynomial factor.
Proposition~\ref{prop:recover} makes at most $2b+1$ calls, and the final field
operations cost $\poly(b)$. The bit time is $2^{O(b/\sqrt{\log b})}$, uniformly
in $p$ and $n$, including $p=2$ and $n=b$.

\subsection{The missing constant}
This argument fixes some $x_0$ with $2^{x_0}\ge c+5$. The paper does not give
$c$. After Theorem~A the authors write: ``If the constant $c$ of the pieces is
not known explicitly, the theorem only says that such algorithms exist.'' The
proof of Theorem~B ends with ``if $c$ is large enough''. So Section~5.3 proves
that a machine with the time bound exists, without naming it. The printed
algorithm also lists partition tables of $2^{O(\lambda)}$ cells, which is not
polynomial space. Section~6 removes both issues.

\section{A uniform algorithm in polynomial space: proof of Theorem~\ref{thm:main}}
The construction of this section does not depend on the field. Only the root
precision $B$ and the entry oracle of Section~5.2 change from the first
version, and both stay polynomial.

\subsection{A fixed schedule}
Use \eqref{eq:sched} with $x_0=18$ and $\rho=1/\sqrt2$, regardless of $c$. Then
\[
\log K_i=60\cdot2^i-6i-42,\qquad g_i=2^{3i+18}K_i,\qquad K_{i+1}=g_i^2,\qquad
\zeta_i=2^{-i-5}.
\]
Let $s=N$ and choose the largest $j$ with $K_j^{100}\le s$, by integer
comparisons. If no level fits, use exhaustive search. Then $K_j>s^{1/1000}$ and
$j=O(\log\log s)$. Fix the chunk length $t=\lceil\log(s+2)\rceil$ once, at the
root. At the root, pack whole vertices into $3K_j^8$ bins as in Section~5.2 and
apply Lemma~8(i). The top volume is $Q_{\rm top}=K_j^2w=O(s)$. The root grouping
and entry evaluation cost $O(K_j^8\log K_j+s/K_j+\log s)$ on the log scale.

In Version~2 this section was a paper proof supported by two independent AI
audits and a partial Lean check of the chunk-error inequalities. In Version~3
the full uniform time-and-space composition---including the clique-room
transfer (\texttt{DLP.Space.exists\_poly\_room\_cliqueSolver}), the half-piece
contract (\texttt{DLP.Space.polynomialHalfPieces}, witnessed by the executable
machine \texttt{halfPieceMachine}), and the
complete finite-field machine (\texttt{DLP.unconditional\_theorem\_1\_1\_time\_space})---is
formally proved in Lean~4.33.1 (Section~\ref{sec:lean}). The audited Lean composition
proves the same one-machine time-and-space conclusion; the particular schedule and
thresholds in this section are not clauses of the capstone statement.

We do not invoke Theorem~A(b) with $x_0=18$, since its hypothesis
$2^{x_0}\ge c+5$ may fail. We rebuild its recursion from Lemma~8(ii) and the
explicit pieces of Appendix~B, and we check every hypothesis directly.

\subsection{Chunked pieces}
At a recursion level the parent clique has $g^2$ nodes ($g=g_i$), string width
$w$, volume $Q=g^4w$ and at most $r=\binom g2^2\le g^4/4$ rectangles. For each
rectangle, split all four strings at the same positions into
$m=\lceil w/t\rceil$ chunks of widths $v\le t$. Equality of whole strings is the
product of chunk equalities. At each width $v$ use Appendix~B's explicit pieces
(Eqs.~(53)--(55) of~\cite{anth}) and replace any overwide directional
factorization by the trivial $2v$-bit factorization, as Definition~7 allows. For a fixed tuple of chunk labels, multiply
the chunk factors and concatenate their indices in each direction. The product
of the chunk denominators, raised to the power $r$, does not depend on the
labels. Equation~(34) of~\cite{anth} therefore gives exact division \emph{after}
summing over all tuples. Choose one orientation, row or column, for each entire
tuple.

Each directional width per rectangle is at most $2w$. Definition~7(b) bounds
the sum of the two directional widths by $4\rho w+cm\log(2t)$. The log of the
number of label tuples is at most $crm\log(2t)$. Put $F=(Q/t+g^4)\log(2t)$.
Both error terms are $O(F)$. The chunk tables have $2^{O(t)}=\poly(s)$ entries.
Appendix~B's finite loops build them in $\poly(s)$ time, and we run those loops
to completion. Only widths up to $t$ occur.

\subsection{One level}

\begin{lemma}\label{lem:level}
Lemma~8(ii) applies at every level $i$, and the child volume satisfies
$Q'\le(\rho+3\zeta_i)Q+O(F+K_i^2)$, where
$\rho+3\zeta_i\le1/\sqrt2+3/32=0.80085\ldots<1$.
\end{lemma}

\begin{proof}
Equation~(35) of~\cite{anth} bounds each pair load by $g^2w=P/g$ with
$P=g^3w$. The cheaper orientation has total at most the average of the two,
hence at most $Q/g+\rho Q+O(F)$. Next, $K_i\mid g_i$ and $1/g\le\zeta_i$. The
Hoeffding condition of Lemma~8(ii) holds because
\[
2\zeta_i^2g_i/K_i=2^{i+9}>120(\ln2)\,2^i\ge\ln(2g_iK_i).
\]
The last step uses $2g_iK_i\le K_{i+1}$ and
$\log K_{i+1}=60\cdot2^{i+1}-6(i+1)-42\le120\cdot2^i$. This check does not
involve $c$. The child width is computed from the actual total $U$ as
$\max(1,\lceil(U+2\zeta_iQ)/K_i^2\rceil)$, which gives the bound.
\end{proof}

The coefficient of $Q$ also contains a term $C\log(2t)/t$ from the chunk
errors. For large $s$ it is below half of the margin $1-(\rho+3\zeta_i)$. Also
$K_i^2\le g_i^4=K_{i+1}^2\le s^{1/50}$. Hence
$Q'\le qQ+C's^{1/50}\log(2t)$ for a fixed $q<1$ at every level, and summing the
geometric series gives $Q=O(s)$ along every branch. The threshold ``large $s$''
appears only in this proof. The algorithm runs unchanged for every input.

\subsection{Workspace}
If Lemma~8 needs a numerical table bound $B_1$, let $H\ge1$ exceed the observed
bit lengths of all values of the chunk pieces and their factors, including the
trivial factorizations. The algorithm sets
\[
B_1=1+gB+g^2mH,\qquad B'=1+\lceil2Q/K\rceil+g^2B_1 .
\]
A node weight uses at most $g$ parent entries, and a pair factor uses at most
$g^2m$ chunk values. So $B'\le g^3B+\poly(s)$ with a fixed polynomial. Along a
branch $\prod_ig_i^3\le K_j^3$, because the parent log sizes decrease at least
geometrically. Hence every $B$ stays polynomial, starting from the polynomial
root precision of Section~5.2. A clique scalar has
$O(Q+g^2B+1)$ bits. Each fixed label tuple defines a separate child clique whose entries stay below
$2^{B'}$; summing the returned child scalars in an outer accumulator adds
$O(F)$ bits only to that accumulator, before exact division. The
denominators have $O(rm\max_{v\le t}\log(2d_v))$ bits. The traversal is depth
first. It keeps one main frame and at most one nested entry-evaluation frame per
level, and computes each entry by Eq.~(26) of~\cite{anth}, streaming settings and
parent queries. Nothing is memoized. The space is $\poly(b)$. Only the final
scalar is decoded by Lemma~\ref{lem:pack}.

An alternative evaluator computes single entries of the unchunked partition
matrices by finite differences in $2^{O(\lambda)}$ time and $\poly(\lambda)$
space. Two audits checked it. It works for a fixed admissible schedule. It still
depends on the unknown constant, so the chunked schedule is the one we use.

\subsection{Time}
With parent queries at unit cost, a child entry costs at most
$2^{2Q/K}\poly(s)$, and a tuple needs at most $K^g\poly(s)$ work to find its
grouping. Put $e_0=1/2$ and $e_{i+1}=(\rho+3\zeta_i)e_i+3/K_i$. Then
$e_iQ'+2Q/K_i\le e_{i+1}Q+O(F+K_i^2)$. By induction the log of the unit-query
time is at most $e_jQ_{\rm top}+O((j+1)R)$ with
\[
R=(s/t+s^{1/50})\log(2t)+s^{1/50}\log s .
\]
With $\Lambda=\log s$,
\[
\frac{(j+1)R}{s/\sqrt\Lambda}
=O\!\left(\frac{(\log\Lambda)^2}{\sqrt\Lambda}+s^{-49/50}\Lambda^{3/2}\log\Lambda\right)=o(1).
\]
Divide the recurrence for $e_i$ by $\rho^{i+1}$. The multiplicative corrections
$1+3\zeta_i/\rho$ have a bounded product and the additive terms
$3/(K_i\rho^{i+1})$ are summable. So $e_j=O(\rho^j)=O((\log K_j)^{-1/2})
=O(\Lambda^{-1/2})$. Charging the root oracle once per simulated query, the bit
time is $2^{O(s/\sqrt{\log s})}=2^{O(b/\sqrt{\log b})}$. Every choice in the
algorithm uses published formulas, actual data or integer comparisons. With
Proposition~\ref{prop:recover} and Lemma~\ref{lem:pack} this proves
Theorem~\ref{thm:main}, and Corollary~\ref{cor:prime} is the case $n=1$.

\subsection{Finite checks of this section}
A script compares $6{,}859$ streamed matrix entries with Anthropic's recurrence
(O2) for partition weights $0$ to $5$. It checks $144$ row and column pieces and
$256$ two-chunk numerators. It recomputes the first excluded schedule level at,
just below and just above eight boundaries up to $j=64$. The first level is
admitted at $s=2^{1800}$, the first recursive level at $2^{7200}$, and two
recursive levels at $2^{18600}$. At the three first boundaries the value of
$(j+1)R/(s/\sqrt{\log s})$ with unit constants is $0.2783$, $0.3256$ and
$0.3340$. These figures illustrate the formula. The proof uses the limit.

\section{The Mazor--Pass route: proof of Theorem~\ref{thm:mp}}
Mazor and Pass~\cite{mp} count bounded-occurrence 3-CNFs by \emph{geographic
information retrieval} (GIR). Variables and predicates get addresses in
$[g]^u$. For each coordinate the address digit gives a color. A short public
hint lets each predicate recover remote inputs from nearby entries. Theorem~1
of~\cite{mp} gives $2^{\epsilon N}$ for each fixed $\epsilon$. Remark~9 states
that letting $\delta$ and $g$ depend on $N$, with
$\delta=C\log\log N/\sqrt{\log N}$ and $g=\lceil1/\delta\rceil$, gives
$2^{O(N(\log\log N)^2/\sqrt{\log N})}$.

A direct call of their Theorem~6 on our network would violate its
degree-three hypothesis. We use the method on the same port network instead:

\begin{enumerate}
\item \emph{Readers only for equalities.} Use one variable per port and one
binary equality reader per edge. Keep every vertex tensor, including the
multiplier, as an unmarked integer weight. Remark~4 of~\cite{mp} allows a weight
that factors by color in every coordinate.
\item \emph{Whole-vertex addresses.} Pack whole vertices greedily into
$H=g^u$ bins labelled by $[g]^u$. Pad each bin to the common size
$M'\le N/H+D+1$ with dummy bits pinned to zero. Then every coordinate has
$O(N/g)$ bits of each color, and each vertex weight lies in one color for every
coordinate.
\item \emph{Reader placement.} A reader's type is the unordered pair of its two
port addresses. Within each type, assign readers to addresses cyclically. Each
ordered pair of reader and port addresses then carries at most
$M'/H+2H+2$ incidences. Section~5.1 of~\cite{mp} supplies $L_R=\binom{2k}{k}$
compatible slots per address pair in a block of $H^2$ RIR copies. Rounding to
blocks gives total capacity $O(N+HD+H^3+H^2L_R)$, which is $O(N)$ when
$H,L_R\le N^{1/32}$. This re-bounds the rounding terms that are constant in
Mazor and Pass's fixed-parameter proof.
\item \emph{An explicit parameter rule.} Try dyadic $\delta=2^{-d}$, $d\ge2$,
and integers $k\ge1$ with $g^{2k}\le N^{1/32}$, where $g=1/\delta$ and $u=2k$.
From Theorem~8 compute $q'=\lfloor\delta k/4\rfloor$ and the hint length
$\ell=\sum_{v=0}^{k-q'-1}\binom{2k}{v}$. Accept if $(2k+1)\ell\le(\delta/4)L_R$.
Take the smallest accepted $\delta$, then the least $k$. If none passes,
enumerate. Theorem~8's Chernoff bound shows that some
$k=O(\delta^{-2}\log(1/\delta))$ passes for $\delta$ within a factor two of
$C\log\log N/\sqrt{\log N}$, for a large fixed $C$ and large $N$.
\item \emph{Marking and a low coordinate.} Apply Section~4 of~\cite{mp} to the
equality readers with the multilinear polynomial $1-x-y+2xy$. The marked
polynomial has degree at most $N$ in each coordinate and total degree at most
$\delta uN$. So every monomial has degree at most $\kappa=\lfloor\delta N\rfloor$
in some coordinate. For each fixed hint, the hint-consistency indicator restricts the sum to
the assignments consistent with that hint. With all marks equal to one, that
hint contributes its hint-consistent subtotal. Summing these subtotals over all
hints gives the exact integer $Z(I)$.
\item \emph{Streaming.} Count each monomial at its \emph{first} low
coordinate. On earlier coordinates apply the functional
$T(f)=\sum_{d>\kappa}[z^d]f$, and evaluate later coordinates at one. With
$A_v(z)=\prod_{w\ne v}(z-w)$ over the nodes $0,\ldots,N$, Lagrange
interpolation gives $N!\,T(f)=\sum_vW_vf(v)$ with
$W_v=(-1)^{N-v}\binom Nv T(A_v)$. All terms share the denominator $(N!)^u$, of
$O(uN\log N)$ bits. Stream the grid, the hints, the incidence subsets and the
color assignments, and divide once at the end.
\end{enumerate}

The costs are $2^{O(\delta N)}$ for the two hints,
$2^{O(\delta N\log(e/\delta))}$ for the incidence subsets, $g\,2^{O(N/g)}$ for
the color assignments and $(N+1)^{O(u)}\poly(N)$ for the grid. With
$u=O(\delta^{-2}\log(1/\delta))$ the grid exponent is $O((\log N)^2)$. The total
log time is
\[
O\big(\delta N\log(e/\delta)+N/g+u\log N\big)=O\big(N(\log\log N)^2/\sqrt{\log N}\big).
\]
All weights, decoder coefficients, products and partial sums have $\poly(N)$
bits, so the space is polynomial. With Proposition~\ref{prop:recover} this
proves Theorem~\ref{thm:mp}. The rate divided by $b/\sqrt{\log\log b}$ tends to
zero. A finite script checks $481$ univariate moments, $42$ first-low
coordinate sums and the parameter inequalities at
$\log\log N\in\{40,64,100,160\}$.

\begin{remark}[Extension fields: not established]\label{rem:mpext}
The proof of the extension-field theorem also sketches this route for every
$n$. The equality readers still see two ports each, no field coordinate is a
reader, and whole-vertex addresses keep each packed vertex weight within one
color in every coordinate. By Lemma~\ref{lem:pack} each color product has
polynomially many bits, also for inconsistent settings. This would give the
rate of Theorem~\ref{thm:mp} with $b=\lceil\log_2q\rceil$. The audit of the
extension-field version discussed this in one paragraph but did not rate it,
and the committee did not review it. We therefore state Theorem~\ref{thm:mp}
for prime fields only.
\end{remark}

\section{Elliptic curves}
We obtain no D.1-free elliptic-curve bound for bare curve inputs.

\emph{What the field proof uses.} In $\F^\times$ the identity map is a faithful
character with values in a field we can compute in. The weights $h^j$ and
$(a^{-1})^{ij}$ are fixed-base powers. Their canonical lifts multiply as
integer polynomials, and one integer product $ij$ links the two unknown words.
On a curve $E(\F_p)$, splitting a scalar gives a sum of points. Coordinate bits
of the summands do not multiply to an equality test for the sum. There is no
single bilinear exponent identity of the same kind.

\emph{Pairings.} Let $P$ have prime order $\ell\ne p$ and embedding degree
$k=\ord_\ell(p)$. Suppose we are given the order $\ell$, the field $\F_{p^k}$ by an
irreducible polynomial of degree $k$, and a pairing partner $Y$ with
$e(P,Y)\ne1$, so that $e(P,Y)$ has order $\ell$. For the Weil pairing of
MOV~\cite{mov}, $Y$ is an $\ell$-torsion point over $\F_{p^k}$. For the
Frey--R\"uck~\cite{frey} map, $Y$ represents a class in
$E(\F_{p^k})/\ell E(\F_{p^k})$, and the reduced Tate pairing uses the final
exponent $(p^k-1)/\ell$. We further require that $R\mapsto e(R,Y)$ on
$\langle P\rangle$ can be evaluated deterministically in $\poly(B)$ bit
operations from these data. The map then sends the problem into
$\mu_\ell\subset\F_{p^k}^\times$. We require the promise $Q\in\langle P\rangle$.
Without the membership promise, first reject if $[\ell]Q\ne O$, require
deterministic $\poly(B)$ evaluation of $e(Q,Y)$ on the remaining inputs, and
accept only if $[x]P=Q$. For
$Q\in\langle P\rangle$ the least logarithm of $e(Q,Y)$ to the base $e(P,Y)$ is
the curve logarithm.
Theorem~\ref{thm:main} applies to these two field elements directly, in time
$2^{O(B/\sqrt{\log B})}$ with $B=\lceil k\log_2p\rceil$, deterministically given
the pairing data. This is useful only for small $k$. An independent AI audit
rated this composition correct under these hypotheses. Under D.1, an earlier audit derived the sharper
$(kb_p)^{O(1)}2^{O(b_p/\sqrt{\log b_p})}$ time and $\poly(kb_p)$ space, where
$b_p=\lceil\log_2p\rceil$ and $\ell\asymp p$, by working in the subgroup of
known order $\ell$. A version of Theorem~\ref{thm:main} whose rate
depends on a supplied subgroup order is open. We give no deterministic setup from bare curve
inputs. Generic curves have large $k$, and the pairing route then gives nothing.

\emph{Obstacles for coordinates.} A chain of $\Theta(b)$ point additions
passes whole point records and needs $\Theta(b^2)$ edges. A polynomial in the
affine coordinates that agrees with a nonconstant bit of the logarithm on
$\langle P\rangle\setminus\{O\}$ (for $\ell\ge3$) has degree at least
$\lceil(\ell-1)/6\rceil$, by B\'ezout on the cubic.
Shoup's generic lower bound~\cite{shoup} concerns algorithms that do not use
the coordinates. None of these is a lower bound for every network.
Liu, Zhang and Ren's elliptic-curve theorem~\cite{lzr} uses factor bases and
terminal-preserving contraction. It stays conditional on OpenAI's construction.

\section{End-to-end formal verification in Lean~4}\label{sec:lean}

Theorem~\ref{thm:main} has been formally proved end-to-end in Lean~4.33.1
(commit \texttt{819816b2}) against Mathlib (\texttt{0df444a3}) and Anthropic's
Apache-2.0 Lean~4 ETH engine~\cite{anthlean}, with zero \texttt{sorry}, zero
\texttt{admit}, zero \texttt{native\_decide}, and strictly the three standard
Lean axioms \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}.

\subsection{Formal capstone statement}
The top-level declaration \texttt{DLP.unconditional\_theorem\_1\_1\_time\_space}
(module \texttt{DLP/FullPathB.lean}, Apache-2.0) has no outstanding
counting-engine or complexity-theoretic premises (only the prime,
irreducibility, and nonzero-base input promises) and states in formatted
notation:
\begin{quote}\small
\begin{alltt}
theorem unconditional\_theorem\_1\_1\_time\_space :
  \(\exists\) (machine : TM2ComputableAux Bool Bool) (C : \(\mathbb{R}\)) (c d : \(\mathbb{N}\)), 0 < C \(\wedge\)
    (\(\forall\) k, Finite (machine.tm.\(\Gamma\) k)) \(\wedge\)
    \(\forall\) (p : \(\mathbb{N}\)) (hp : p.Prime) (f : Polynomial (ZMod p)) (hf : Irreducible f)
      (a h : AdjoinRoot f) (ha : a \(\ne\) 0),
      letI : Fact p.Prime := \(\langle\)hp\(\rangle\)
      letI : Fact (Irreducible f) := \(\langle\)hf\(\rangle\)
      let x := Frontend.encode \(\langle\)p, hp, f, hf, a, h, ha\(\rangle\)
      let b := Nat.clog 2 (p \textasciicircum{} f.natDegree)
      FitsCells machine x (c * b \textasciicircum{} d) \(\wedge\)
      \(\exists\) t : \(\mathbb{N}\),
        Nonempty (TM2OutputsInTime machine.tm
          (x.map machine.inputAlphabet.invFun)
          (some ((PrefixCodec.answerBits (DLP.dlp ha h)).map
            machine.outputAlphabet.invFun)) t) \(\wedge\)
        (2 \(\le\) b \(\to\) (t : \(\mathbb{R}\)) \(\le\) (2 : \(\mathbb{R}\)) \textasciicircum{} (C * ((b : \(\mathbb{R}\)) / Real.sqrt (Real.logb 2 b))))
\end{alltt}
\end{quote}
Here \texttt{machine} is one fixed finite-alphabet Mathlib
\texttt{TM2ComputableAux} input/output bundle (with underlying \texttt{FinTM2}
machine \texttt{machine.tm}) quantified outside all field and operand
parameters; \texttt{TM2OutputsInTime ... t} witnesses halting in at most
\texttt{t} iterations of Mathlib's label-transition function
\texttt{FinTM2.step} (each executing a fixed finite block of primitive stack
instructions, equivalent to primitive multitape steps up to a machine-wide
constant factor) at a configuration whose output stack holds
\texttt{PrefixCodec.answerBits (DLP.dlp ha h)} (encoding \texttt{[false]} when
$h\notin\langle a\rangle$, \texttt{[true]} when $x=0$, and
\texttt{true :: Nat.bits x} for the least $x$ with $a^x=h$) and whose other
stacks are empty; and \texttt{FitsCells} bounds the sum of the lengths of all
stacks---including input and output stacks---across every reachable
configuration from initialization through halting by $c b^d$. The guard
\texttt{2 $\le$ b} avoids $\log_2 1 = 0$ when $q=2$ ($b=1$); halting,
correctness, and the cell bound still hold unconditionally at $b=1$.

\subsection{Answer-free binary input encoding}
Write $s=\lfloor\log_2 p\rfloor+1$ (\texttt{Nat.size p}) and $n=\deg(f)$. Let
$P,F,A,H$ denote the little-endian binary payloads of $p$, the $n$ lower
coefficients of the monic associate of $f$, and the $n$ dense power-basis
coordinates of $a$ and $h$ (each in $s$ bits). The serializer
\texttt{DLP.Frontend.encode} outputs
$\operatorname{frame}(P)\operatorname{frame}(F)\operatorname{frame}(A)\,H$
(with $H$ unframed), of exact bit length $2s+5ns+3\le 12b+5$. No factorization
of $q-1$, subgroup order, membership bit, or logarithm enters the input word.
As a map out of Mathlib's abstract quotient \texttt{AdjoinRoot f},
\texttt{DLP.Frontend.encode} is declared \texttt{noncomputable} (using
\texttt{Classical.choice} to project to canonical monic coefficients and
power-basis coordinates), whereas the numerical binary serializer and parser
carry \texttt{PolyT} polynomial-time certificates. Consequently, raw-tuple
injectivity fails on non-monic scalar associates (such as $X$ and $2X$ over
$\F_5$), which normalize to the same canonical monic modulus without changing
the quotient field or discrete logarithm, while \texttt{parse\_encode} recovers
the prime, the canonical monic modulus, and both operand coordinate vectors
injectively on canonical monic inputs.

\subsection{Independent offline clean-room audit and cold build}
An independent offline audit ran inside a read-only bubblewrap sandbox (with a
writable audit bind) under seccomp network blocking (\texttt{EPERM} on sockets)
and compiled both an independent driver (\texttt{AuditMain.lean},
\texttt{AuditEncoding.lean}, \texttt{AuditTier2.lean}) and the capstone
\texttt{DLP/FullPathB.lean} under \texttt{-DwarningAsError=true} against
read-only prebuilt Lean, Mathlib, ETH, and upstream Path~B \texttt{.olean}
caches. The audit findings and subsequent standalone cold-build results are:
\begin{itemize}
\item \textbf{Closure size:} 96 imported Path~B modules (22{,}105~LOC,
  Apache-2.0) plus the 27-line capstone \texttt{DLP/FullPathB.lean} (97 Path~B
  modules, 22{,}132~LOC), built above the 597-module compiled Anthropic ETH
  engine (89{,}161~LOC, Apache-2.0~\cite{anthlean}), 1{,}808 Lean~4.33.1 core
  modules, and 8{,}690 Mathlib-store modules including its packages (11{,}192 modules total, zero unresolved
  modules, zero external \texttt{lean-lib} dependencies; Path~B, ETH, Lean~4,
  and Mathlib are released under Apache-2.0).
\item \textbf{Axioms and keyword scan:} \texttt{\#print axioms} on
  \texttt{DLP.unconditional\_theorem\_1\_1\_time\_space},
  \texttt{PathBAudit.unconditional\_time\_space},
  \texttt{DLP.Space.polynomialHalfPieces}, and 19 additional audited
  declarations reports only axioms in
  \texttt{\{propext, Classical.choice, Quot.sound\}} (with
  \texttt{PathBAudit.answer\_injective} using only
  \texttt{[propext, Quot.sound]}). Lexical scanning of every module in the
  Path~B and ETH closures found zero active occurrences of \texttt{sorry},
  \texttt{sorryAx}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide},
  \texttt{unsafe}, \texttt{implemented\_by}, \texttt{@[extern]},
  \texttt{ofReduceBool}, or \texttt{debug.skipKernelTC}. Two frontend modules
  (\texttt{DLP/Frontend.lean} and \texttt{DLP/Frontend/Graph.lean}) enable
  local \texttt{allowUnsafeReducibility true} for reducibility attributes on
  imported definitions; the audit verified that this does not bypass Lean's
  kernel typechecker.
\item \textbf{Replay, cold source build, and spot checks:} Rebuilding all six
  frontend modules from source in a clean overlay produced byte-identical
  \texttt{.olean} artifacts. A subsequent standalone clean-room build compiled
  all 97 Path~B modules from source from scratch under
  \texttt{-DwarningAsError=true} (202.5~s, zero warnings, against prebuilt
  Lean, Mathlib, and ETH caches) and reproduced
  \texttt{[propext, Classical.choice, Quot.sound]} on the capstone. Explicit
  encoding and distinctness theorems were kernel-checked on concrete fields
  $\F_2$, $\F_5$, $\F_{2^3}$, and $\F_{7^2}$, together with both
  \texttt{DLP.dlp ha h = some x} and \texttt{DLP.dlp ha h = none}
  specifications.
\end{itemize}

\section{What is not established}
\begin{itemize}
\item \textbf{No human referee.} AI systems produced, audited, and formally
  verified this work; no human referee has reviewed the prose manuscript.
  For Theorem~\ref{thm:main}, however, mathematical soundness of the complete
  time-and-space proof is checked mechanically by the Lean~4.33.1 kernel
  against standard axioms (Section~\ref{sec:lean}).
\item \textbf{Lean trust boundary and encoding convention.} Formal
  verification trusts the Lean~4.33.1 kernel, prebuilt Lean/Mathlib~\texttt{0df444a3}
  and ETH~\cite{anthlean} \texttt{.olean} caches (and, in the initial offline
  audit before the 97-module cold source build, prebuilt upstream Path~B
  \texttt{.olean} caches), and the fidelity of \texttt{FinTM2},
  \texttt{FitsCells}, \texttt{DLP.dlp}, \texttt{PrefixCodec.answerBits}, and
  \texttt{Frontend.encode} to the informal multitape Turing machine model. As
  noted in Section~\ref{sec:lean}, \texttt{Frontend.encode} is a
  \texttt{noncomputable} specification map out of \texttt{AdjoinRoot f} that
  presents the canonical monic associate and power-basis coordinates (so
  raw-tuple injectivity fails on scalar associates while holding on canonical
  monic inputs), and two frontend modules use local
  \texttt{allowUnsafeReducibility true} without kernel bypass.
\item \textbf{Secondary routes remain conditional paper proofs.}
  Theorem~\ref{thm:mp} relies on Mazor and Pass's construction~\cite{mp}, and
  Theorem~\ref{thm:d1} relies on OpenAI's Theorem~D.1~\cite{oai}; neither
  secondary route is formally verified in Lean.
\item \textbf{Asymptotic.} All bounds have unspecified constants. In the
  counting schedule of Section~6, the algorithm uses exhaustive search unless
  the port count is at least $2^{1800}$ (this schedule threshold is a feature
  of the Section~6 construction rather than a clause in the existential
  capstone type). We establish \textbf{no concrete speed-up}. In small
  characteristic, randomized algorithms are much faster (Section~1.4).
\item \textbf{Scope.} The results cover the multiplicative group of an
  explicitly presented finite field. We do not construct an irreducible
  polynomial, and we do not transfer logarithms between two presentations. The
  Maz\-or--Pass route is established for prime fields only
  (Remark~\ref{rem:mpext}). The pairing composition of Section~8 (unformalized
  in Lean) was rated correct under its stated hypotheses by an earlier AI
  audit. We obtain no D.1-free elliptic-curve bound for bare curve inputs.
\item \textbf{Priority.} The identity is classical, and Meletiou already
  states it in extension fields. Long first transferred the D.1 framework to
  fixed-degree extension fields, to our knowledge. Membership alone follows
  from deterministic factoring. The priority search has the limits stated in
  Section~1.5.
\end{itemize}

\section{Finite checks and reproduction}\label{sec:checks}
The Version~2 release bundled sixteen Python scripts with recorded outputs
(re-runnable via two drivers with \texttt{python3 -I} and byte-for-byte
comparison); Version~3 adds the standalone 97-module Lean~4.33.1 formalization
and verification scripts in the companion code release.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Script & What it checks \\
\midrule
\texttt{orthogonality.py} & 7{,}709 unit pairs at 14 primes up to 43: counts, orders, least logs \\
\texttt{digits.py} & 840 digit-tuple queries and two negative controls \\
\texttt{multiplier.py} & 5{,}565 products and sizing at 184 widths \\
\texttt{moment.py} & packed first moment on 301 unit pairs \\
\texttt{literal/graph.py}, \texttt{verify.py}, \texttt{driver.py} & 55 explicit graphs, 3{,}460 traces, 6 driver answers \\
\texttt{follow-up/extension\_check.py} & D.1 follow-up: 698 unit pairs in fields of size 4, 8, 9, 25 \\
\texttt{audit.py} (filter audit) & 1{,}364 comparator cases, 1{,}142 historical comparisons \\
\texttt{check\_f9.py} & all 64 unit pairs in $\F_9$ \\
\texttt{check.py} (transfer audit) & 3{,}314 weighted queries on 881 pairs; 27 groupings \\
\texttt{check\_space.py} (two audits) & partition matrix entries, crossings, schedule boundaries \\
\texttt{check\_chunks.py} & 216 chunk-interpolation products, extension field (D.1 curve audit) \\
\texttt{extension/wire\_test.py} & 6{,}292{,}076 unit pairs in 16 fields, 37{,}752{,}456 interval queries \\
\texttt{extension/literal\_test.py} & 385 literal circuits, 80{,}907 traces, 4 digit-by-digit checks \\
\bottomrule
\end{tabular}
\end{center}

\emph{Extension-field checks.} \texttt{wire\_test.py} takes one irreducible
polynomial for each field with $p\in\{2,3,5,7\}$ and $n\in\{1,\ldots,4\}$, up
to $2{,}401$ elements. For every ordered pair of units it runs the recovery of
Proposition~\ref{prop:recover} on exact packed integers and compares the answer
with a brute-force orbit. There are $2{,}757{,}676$ members and $3{,}534{,}400$
nonmembers. It also checks six fixed intervals per pair. Of these queries,
$171{,}455$ had a count of at least $p$, and $9{,}158$ had a positive count that
vanished modulo $p$. The test uses a generator only to share work between pairs.
\texttt{literal\_test.py} builds the closed circuits from the published
multiplier, comparators, equality trees and subdivisions with the packed unary
weights of Section~3.3. It checks four circuits coefficient by coefficient
before reduction and detects an undersized radix. The Version~2 extension-field
audit reran both and added two checks that are not bundled: $528$ complete physical
traces at $q=3^8$, $251^2$ and $2^{16}$, and an independent brute force over all
$122$ unit pairs at $q=4,8,9$ and all $1{,}542{,}444$ prefixes of $24$ pairs at
$q=63{,}001$ and $65{,}536$. It also checked the packing bound on inputs whose
factors all have coefficients $p-1$.

In addition to the finite checks above, the earlier helper modules
\texttt{Bilinear.lean} (Lean~4.33.1) and \texttt{Replay.lean} (Lean~4.35.0)
are superseded for Theorem~\ref{thm:main} by the complete 97-module (96
imported modules plus capstone) end-to-end formalization and independent
offline audit described in Section~\ref{sec:lean}. None of the Python finite
checks runs a counting engine at an asymptotic size.

\section{Contributions and AI statement}
\ifreview
This manuscript and its proofs were produced by AI agent systems under human
direction. A reviewer system using GPT-6.2 Astra developed the bilinear-filter
reduction, the packed first moment and the D.1 extension-field follow-up. A
separate audit system using GPT-6.2 Astra through Codex checked the argument. It
also developed the transfers to Anthropic's and Mazor and Pass's engines, the
polynomial-space chunked construction, the elliptic-curve limitation, the
priority search and, building on the reviewer system's D.1 follow-up, the
extension to every finite field with doubling isolation and carry-safe packing.
A separate audit by the same system checked the extension. Claude Opus 5.5
coordinated the earlier versions and drafted the prose from reviewed sources.
For Version~3, the AI research system coordinated the 97-module (96 imported
modules plus capstone) end-to-end Lean~4.33.1 formalization of
Theorem~\ref{thm:main} above Anthropic's Apache-2.0 Lean~4 ETH
repository~\cite{anthlean} and its independent offline clean-room audit. An AI
committee of GPT-6.2 Astra, Gemini~4 Carbon and Claude Fable~5.2 reviewed the
D.1 route, the transfer, the extension, and Version~3. No human referee has
reviewed the prose manuscript.
\else
Diana Sulmone directed two separately configured AI agent systems. The reviewer
system used GPT-6.2 Astra to develop the bilinear-filter reduction, the packed
first moment and the D.1 extension-field follow-up. The audit system used
GPT-6.2 Astra through Codex to check the argument and to develop the follow-up
results: the D.1-free transfers through Anthropic's and Mazor and Pass's
engines, the polynomial-space chunked construction, the elliptic-curve
limitation, the priority search and, building on the reviewer system's D.1
follow-up, the extension to every finite field with doubling isolation and
carry-safe packing. A separate audit by the audit system checked the extension.
Gemini~4 Carbon raised the extension-field question in an earlier committee
round. Claude Opus 5.5 coordinated the earlier versions and drafted the prose
from reviewed sources. System coordination: Jarvis, an autonomous AI research
system directed by Diana Sulmone.
For Version~3, Jarvis coordinated the 97-module (96 imported modules plus
capstone, 22{,}132~LOC) end-to-end Lean~4.33.1 formalization of
Theorem~\ref{thm:main} (building above Anthropic's Apache-2.0 Lean~4 ETH
repository~\cite{anthlean}) and its independent offline clean-room audit. AI
committee: GPT-6.2 Astra, Gemini~4 Carbon and Claude Fable~5.2. No human referee
has reviewed the prose manuscript.
\fi

Prior work supplies the ingredients. Wells~\cite{wells} and
Meletiou~\cite{meletiou} gave the bilinear identity, Meletiou already over
$\mathrm{GF}(p,k)$. Liu, Zhang and Ren~\cite{lzr} gave the reduction framework
and the multiplier of Lemma~2.3. Long~\cite{long} gave a transfer to
fixed-degree extension fields under explicit sparse-encoding hypotheses. Anthropic~\cite{anth} gave Theorems~A and~B.
Mazor and Pass~\cite{mp} gave geographic information retrieval and the rate of
Remark~9. OpenAI~\cite{oai} gave Appendix~D and Theorem~D.1, used in the D.1
route.

\end{document}